\documentclass[a4paper,11pt]{article}
\usepackage[english]{babel}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\remd}{\operatorname{rem}}
\newcommand{\quo}{\operatorname{quo}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathbf 1}

\newcommand{\op}{\mathrm{op}}
\newcommand{\TTM}{\mathrm{TTM}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}

\title{A square-root lower bound for operator entanglement\\
in an integrable quantum spin chain}
\author{Bal\'azs Pozsgay\\[0.4em]
\small MTA-ELTE ``Momentum'' Integrable Quantum Dynamics Research Group,\\
\small ELTE E\"otv\"os Lor\'and University, Budapest, Hungary}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Building on ideas from an earlier result for an integrable brickwork
circuit, we prove a square-root lower bound on von Neumann operator
entanglement in continuous time. The local Hamiltonian density of our
homogeneous integrable spin chain can be viewed as a quantum deformation
of the circuit gate, with XXZ anisotropy $\Delta$ as the deformation
parameter; at $\Delta=1$ it recovers the original gate. For each
$-1<\Delta<1$, we prove that the evolution of a specific one-site
operator satisfies the infinite-volume bound
$S_{\op}(t)\ge c_\Delta\sqrt t-C_\Delta\log(t+1)$ for $t\ge1$,
with $c_\Delta>0$.
\end{abstract}

\section{Introduction}

An initially local operator can spread through a spin chain while
its operator entanglement grows slowly. To measure this entanglement,
we treat the time-evolved operator as a normalized vector, keep the
two copies of each site together, and compute the von Neumann entropy
across a fixed spatial cut. For integrable dynamics, it was widely
conjectured that this entropy grows at most logarithmically with time.
For generic chaotic dynamics, linear growth is
expected~\cite{AlbaDubailMedenjak2019}. In solvable free-fermion chains this
entropy can stay bounded or grow logarithmically, depending on the
operator~\cite{ProsenPizorn2007,PizornProsen2009,Dubail2017}.
For the interacting Rule 54 automaton, Alba, Dubail, and Medenjak
proved a logarithmic upper bound and found numerical evidence for
logarithmic growth in an XXZ chain.
Jacoby and Gopalakrishnan studied late-time saturation at finite
length and found numerical evidence for a volume law in the
Heisenberg chain~\cite{JacobyGopalakrishnan2025}. Here we take the
infinite-chain limit at fixed time before studying long-time growth.

Tonetto and Dubail found square-root growth for certain local spin
operators under random free-fermion dynamics, including a Brownian
Hamiltonian~\cite{TonettoDubail2026}. The integrable brickwork circuit
of Ref.~\cite{Pozsgay2026SquareRoot} gives a deterministic example
with an exact leading square-root term. Can a homogeneous,
time-independent integrable Hamiltonian also produce growth faster
than logarithmic? We prove a square-root lower bound for such a
Hamiltonian on a chain with four states per site. This example rules
out a general logarithmic upper bound based on Yang--Baxter
integrability alone.

We take the local exchange and the one-site source from the
brickwork circuit. Each lattice site contains two qubits, one
carrying a label and the other a color. On an open chain, a nonlocal
change of basis introduced in Ref.~\cite{Pozsgay2026Chaotic} maps the
label dynamics to an ordinary spin-$1/2$ XXX chain at the isotropic
point $\Delta=1$, and, as we show below, to a spin-$1/2$ XXZ chain
after quantum deformation. In the physical basis, however, each exchange of
unlike labels also acts on the two color qubits on that bond, so the
colors retain information about label transport across the cut. At
infinite temperature, ballistic label transport produces typical net
charge transfers of order $\sqrt t$ rather than $t$ because
opposite-moving fluctuations cancel on average. The resulting color
correlations drive faster-than-logarithmic growth of operator
entanglement, a feature often associated with chaotic dynamics.

To turn this mechanism into a rigorous bound, we first construct the
open-chain decoupling unitary, establish Yang--Baxter integrability of
the deformed chain, and realize the decoupling explicitly through a
conserved color polynomial. We then bound the physical operator
entanglement from below in terms of label charge transfer, convert
variance estimates into a first-moment bound, and finally control XXZ
transport and the thermodynamic limit.

\section{Hamiltonian and main result}\label{sec:model}

\subsection{The deformed color-shear Hamiltonian}

A site has basis $\ket{s,c}$, with label $s=A,B$ and color $c=0,1$. On
each bond $(j,j+1)$ we order the colors by physical site. The binary
shear of Ref.~\cite{Pozsgay2026SquareRoot} acts on the two color
qubits by
\begin{equation}\label{eq:shear}
 C_{j,j+1}\ket{c,d}=\ket{c\oplus d,d},
\end{equation}
where $\oplus$ denotes addition modulo two, so
$C_{j,j+1}^\dagger=C_{j,j+1}$. Grouping the label factors together and
the color factors together, let $P_{\mathrm{s},j,j+1}$ project onto
pairs with the same label ($AA,BB$), and let
$P_{\mathrm{d},j,j+1}=I-P_{\mathrm{s},j,j+1}$ project onto pairs with
different labels ($AB,BA$); both projectors act as the identity on the
colors. On unlike labels the exchange operator is
\begin{equation}\label{eq:exchange}
 X_{j,j+1}=\ket{AB}\bra{BA}\otimes C_{j,j+1}
          +\ket{BA}\bra{AB}\otimes C_{j,j+1}^\dagger.
\end{equation}
The circuit gate in Eq.~(4) of Ref.~\cite{Pozsgay2026SquareRoot} is
$R_{j,j+1}=P_{\mathrm{s},j,j+1}+X_{j,j+1}$: it fixes equal-label
pairs, while on unlike pairs it exchanges the labels and adds the
right color bit to the left one.

Taking $R_{j,j+1}$ as a nearest-neighbor Hamiltonian density yields
the binary-shear case of the isotropic integrable spin chain studied
in Ref.~\cite{Pozsgay2026Chaotic}. To reach the easy-plane regime
$-1<\Delta<1$, where spin transport is ballistic, we deform the
diagonal weight on equal-label pairs from $1$ to a real anisotropy
parameter $\Delta$. With $\hbar=1$, the Hamiltonian on an open
interval $\Lambda$ is
\begin{equation}\label{eq:hamiltonian}
 H_{\Delta,\Lambda}
 =\sum_{j,j+1\in\Lambda}h_{\Delta,j,j+1},
 \qquad h_{\Delta,j,j+1}=X_{j,j+1}+\Delta P_{\mathrm{s},j,j+1}.
\end{equation}
In the ordered label sectors $AA,AB,BA,BB$, its two-site density has
the block form
\begin{equation}\label{eq:ham-block}
 h_{\Delta,j,j+1}=
 \begin{pmatrix}
 \Delta I_4&0&0&0\\
 0&0&C_{j,j+1}&0\\
 0&C_{j,j+1}^{\dagger}&0&0\\
 0&0&0&\Delta I_4
 \end{pmatrix},
\end{equation}
where each block acts on the two color qubits and every bond carries
the same density. At $\Delta=1$, the density \eqref{eq:ham-block}
recovers $R_{j,j+1}$, and for every $\Delta$ the total number of $A$
labels is conserved. On an isolated bond, for instance,
\begin{equation}\label{eq:bond-superposition}
 e^{-it h_{\Delta,j,j+1}}\ket{A,0;B,1}
 =\cos t\,\ket{A,0;B,1}-i\sin t\,\ket{B,1;A,1}.
\end{equation}
Both amplitudes are nonzero for generic $t$, and in a chain every
unlike bond in a basis configuration contributes a first-order
amplitude for a distinct configuration. Thus continuous-time evolution
under \eqref{eq:hamiltonian} generates coherent superpositions.

\subsection{Operator entanglement and the lower bound}

On the balanced open interval $\Lambda_m=\{1-m,\ldots,m\}$, place the
source $O_\times=\ket{B,0}\bra{A,0}$ at site $1$, just to the right of
the cut $0|1$. Its evolution is
\begin{equation}\label{eq:operator-evolution}
 O_m(t)=e^{-itH_{\Delta,\Lambda_m}}O_\times e^{itH_{\Delta,\Lambda_m}}.
\end{equation}
We vectorize $O_m(t)$ in the full physical Hilbert space via the map
$\ket{a}\bra{b}\mapsto\ket{a}_{\rm k}\otimes\ket{b}_{\rm b}$ and
normalize it in Hilbert--Schmidt norm. Grouping the ket and bra copies
of each site together induces the bipartition
$(\mathcal H_L\otimes\mathcal H_L^*)\otimes(\mathcal H_R\otimes\mathcal H_R^*)$
across the cut $0|1$. In terms of the Schmidt probabilities $p_\alpha$ of
this vector, the finite- and infinite-volume entropies are
\begin{equation}\label{eq:entropy-def}
 S_m(t)=-\sum_\alpha p_\alpha\log p_\alpha,\qquad
 S_{\op}(t)=\lim_{m\to\infty}S_m(t).
\end{equation}
All logarithms are natural. The thermodynamic limit is taken at fixed
$t$, before the long-time limit.

\begin{theorem}\label{thm:main}
For every fixed $-1<\Delta<1$, the limit in \eqref{eq:entropy-def}
exists and is finite at each $t\ge0$. For the color shear and source
defined above,
\begin{equation}\label{eq:main-hamilton}
 S_{\op}(t)\ge c_\Delta\sqrt t-C_\Delta\log(t+1),
 \qquad t\ge1,
\end{equation}
with $c_\Delta>0$ and $C_\Delta<\infty$. The interval includes the
free-fermion label point $\Delta=0$ and both rational and irrational
values of $\arccos(\Delta)/\pi$.
\end{theorem}

The proof of Theorem~\ref{thm:main} links a sequence of estimates of
the form
$S_{\op}(t)\approx S_{m(t)}(t)\gtrsim(\log2)J_{\mathrm{abs}}(t)
\gtrsim m_2(t)^{3/2}/m_4(t)^{1/2}\gtrsim\sqrt t$ on a linear
light-cone window $m(t)=O(1+t)$. We first decouple labels from colors
on open chains, establish Yang--Baxter integrability of the deformed
model, and construct an explicit conserved color polynomial for the
binary shear. Next, measuring the final ket and bra labels on each
side of the cut bounds $S_m(t)$ from below by the mean absolute charge
transfer $J_{\mathrm{abs}}$, with coherent interference among initial
charge sectors costing at most a logarithmic correction. A
fourth-moment upper bound from the infinite-temperature charge
marginals then converts a linear-in-$t$ variance lower bound into
$J_{\mathrm{abs}}=\Theta(\sqrt t)$. Finally, a quasilocal conserved
charge of the XXZ label chain and Lieb--Robinson locality supply that
variance lower bound, while entropy continuity along consecutive open
intervals establishes the thermodynamic limit $S_{\op}(t)$ and extends
the bound to the Hermitian part of the source.

\section{Open-chain decoupling, integrability, and the conserved polynomial}\label{sec:decoupling}

\subsection{General sorting unitary and XXZ decoupling}\label{sec:sorting}

The open-chain decoupling of labels and colors is not specific to the
binary shear \eqref{eq:shear}: it was constructed in
Ref.~\cite{Pozsgay2026Chaotic} for an arbitrary two-qubit color
unitary $C\in U(4)$ acting on every bond in \eqref{eq:exchange}. For
any unitary $C\in U(4)$, the local gate
$R_{j,j+1}(C)=P_{\mathrm{s},j,j+1}+X_{j,j+1}(C)$ satisfies the
symmetric-group relations
\begin{equation}\label{eq:braid-alg}
 R_{j,j+1}^\dagger=R_{j,j+1},\qquad R_{j,j+1}^2=I,\qquad
 R_{j,j+1}R_{j+1,j+2}R_{j,j+1}=R_{j+1,j+2}R_{j,j+1}R_{j+1,j+2},
\end{equation}
together with commutation on disjoint bonds; no Yang--Baxter
constraint on $C$ itself is required, only unitarity and the presence
of two label types~\cite{Pozsgay2026Chaotic}.

Consider an open chain of length $L$ at fixed label counts $N_A$ and
$N_B=L-N_A$. Grouping labels and colors keeps the full Hilbert space
in the tensor-product form $\mathcal H^{\rm label}_{L,N_B}\otimes(\mathbb C^2)^{\otimes L}$,
with colors ordered by physical site. Choose the sorted reference
label word $w_0=A^{N_A}B^{N_B}$. Every label word $w$ with the same
counts can be reached from $w_0$ by a sequence of adjacent label
exchanges, and applying the corresponding local gates defines a
unitary color map $U_w$ via
\begin{equation}\label{eq:sorting-path}
 R_{j_r,j_r+1}\cdots R_{j_1,j_1+1}(\ket{w_0}\otimes\chi)
 =\ket{w}\otimes U_w\chi,
\end{equation}
with $U_{w_0}=I$. Because the local gates generate a representation of
the symmetric group $S_L$ by \eqref{eq:braid-alg}, the product depends
only on the resulting permutation of sites, and because every gate
acts as the identity on equal-label pairs, the stabilizer
$S_{N_A}\times S_{N_B}$ of $w_0$ acts trivially on
$\ket{w_0}\otimes(\mathbb C^2)^{\otimes L}$. Hence $U_w$ is
independent of the chosen exchange path from $w_0$ to
$w$~\cite{Pozsgay2026Chaotic}.

Assembling these maps across all label words defines the unitary
transformation
\begin{equation}\label{eq:sorting-G}
 \mathcal G(\ket{w}\otimes\chi)=\ket{w}\otimes U_w\chi.
\end{equation}
Appending a single bond exchange $R_{j,j+1}$ to a path from $w_0$ to
$w$ yields a path to the swapped word $\pi_jw$, so
\begin{equation}\label{eq:sorting-bond}
 \mathcal G^\dagger R_{j,j+1}(C)\mathcal G
 =P^{\mathrm{label}}_{j,j+1}\otimes I_{\mathrm{col}},
\end{equation}
where $P^{\mathrm{label}}_{j,j+1}$ swaps neighboring labels and acts
as the identity on equal-label pairs~\cite{Pozsgay2026Chaotic}.

Crucially, because $\mathcal G$ preserves every label configuration
$w$, it commutes with the diagonal label projectors
$P_{\mathrm{s},j,j+1}$ and $P_{\mathrm{d},j,j+1}$. Subtracting
$P_{\mathrm{s},j,j+1}$ from \eqref{eq:sorting-bond} shows that
$\mathcal G^\dagger X_{j,j+1}(C)\mathcal G
=X^{\mathrm{label}}_{j,j+1}\otimes I_{\mathrm{col}}$, where
$X^{\mathrm{label}}_{j,j+1}=\ket{AB}\bra{BA}+\ket{BA}\bra{AB}$.
Consequently, the exact same sorting unitary $\mathcal G$ decouples
the deformed Hamiltonian \eqref{eq:hamiltonian} on any open interval
$\Lambda$ for every anisotropy $\Delta$ and every $C\in U(4)$:
\begin{equation}\label{eq:sorting-xxz}
 \mathcal G^\dagger H_{\Delta,\Lambda}\mathcal G
 =H_{\Delta,\mathrm{label},\Lambda}\otimes I_{\mathrm{col}},
\end{equation}
where, with $\sigma^z\ket{A}=\ket{A}$, the label Hamiltonian is the
open spin-$1/2$ XXZ chain
\begin{equation}\label{eq:hamiltonian-label}
 H_{\Delta,\mathrm{label},\Lambda}
 =\frac12\sum_{j,j+1\in\Lambda}
 \left(\sigma_j^x\sigma_{j+1}^x+\sigma_j^y\sigma_{j+1}^y+
       \Delta\sigma_j^z\sigma_{j+1}^z+\Delta I\right).
\end{equation}
In this transformed basis, the color qubits carry no dynamics and
every open-chain XXZ energy level acquires a $2^L$-fold degeneracy,
reflecting the nonlocal Hilbert-space fragmentation analyzed at
$\Delta=1$ in Ref.~\cite{Pozsgay2026Chaotic}. The unitary $\mathcal G$
also transports all open-chain XXZ conserved quantities to the
physical chain. Because $U_w$ depends on the entire label word $w$,
however, $\mathcal G$ acts nonlocally across any spatial cut; physical
observables therefore couple labels and colors, and computing physical
operator entanglement requires tracking the action of $\mathcal G$ on
the colors.

\subsection{Yang--Baxter integrability of the deformed model}\label{sec:ybe}

The same sorting unitary immediately establishes that the deformed
Hamiltonian \eqref{eq:hamiltonian} arises from a solution of the
Yang--Baxter equation, not merely from a nonlocal unitary equivalence
on open chains.

At the isotropic point $\Delta=1$, the involutive braid operator
$R_{j,j+1}(C)$ admits the regular rational Baxterization
\begin{equation}\label{eq:rational}
 \check R_{\rm rat}(z)=\frac{I+zR_{j,j+1}}{1+z}
          =I+z(R_{j,j+1}-I)+O(z^2),
\end{equation}
whose large-$z$ limit recovers $R_{j,j+1}$, while expanding at the
origin with $z=-i\delta$ produces the generator $R_{j,j+1}-I$ (the
Hamiltonian density of Ref.~\cite{Pozsgay2026Chaotic} up to a constant
energy shift). To deform the label interaction into the easy-plane
regime, we assign trigonometric six-vertex weights to the label
sector~\cite{LZP2019}: equal-label pairs stay with amplitude one,
while unlike pairs have amplitudes both to stay and to exchange with
the color gate $C$ on exchange, giving
\begin{equation}\label{eq:trigonometric}
 \check R_\gamma(z)
 =P_{\mathrm{s},j,j+1}
  +\frac{\sin\gamma}{\sin(\gamma+z)}P_{\mathrm{d},j,j+1}
  +\frac{\sin z}{\sin(\gamma+z)}X_{j,j+1},
 \qquad 0<\gamma<\pi .
\end{equation}
On three sites, the sorting unitary $\mathcal G$ of
Section~\ref{sec:sorting} transforms $P_{\mathrm{s}}$,
$P_{\mathrm{d}}$, and $X$ simultaneously on both bonds into their
label-only counterparts tensored with $I_{\mathrm{col}}$, so
$\mathcal G^\dagger\check R_{\gamma,j,j+1}(z)\mathcal G
=\check R^{\mathrm{6v}}_{\gamma,j,j+1}(z)\otimes I_{\mathrm{col}}$
for $j=1,2$. Conjugating the braided six-vertex Yang--Baxter equation
for $\check R^{\mathrm{6v}}_\gamma(z)$ by this three-site unitary
$\mathcal G$ directly yields the Yang--Baxter equation for the
physical matrix \eqref{eq:trigonometric} itself (for every unitary
$C\in U(4)$). Taking $z=\gamma u$ and sending $\gamma\to0$ recovers
the rational matrix $\check R_{\rm rat}(u)$.

At $z=0$ the matrix \eqref{eq:trigonometric} equals the identity, and
the derivatives of the stay and exchange amplitudes are $-\cot\gamma$
and $1/\sin\gamma$, respectively. Setting $\Delta=\cos\gamma$ and
$z=-i\delta\sin\gamma$ therefore yields
\begin{equation}\label{eq:short-time}
 \check R_\gamma(-i\delta\sin\gamma)
 = I-i\delta\bigl(X_{j,j+1}-\Delta P_{\mathrm{d},j,j+1}\bigr)+O(\delta^2).
\end{equation}
Shifting the generator $X_{j,j+1}-\Delta P_{\mathrm{d},j,j+1}$ by
$\Delta I$ moves the diagonal energy onto equal-label pairs and
recovers precisely the Hamiltonian density $h_{\Delta,j,j+1}$ in
\eqref{eq:hamiltonian}.

\subsection{The conserved Newton polynomial for the binary shear}\label{sec:newton}

For a general color unitary $C\in U(4)$, the sorting map $U_w$ in
\eqref{eq:sorting-path} is an ordered product of noncommuting
two-qubit gates, which makes its entanglement across a spatial cut
difficult to evaluate in closed form. Specializing back to the binary
shear \eqref{eq:shear}, however, gives an explicit algebraic
description in terms of a conserved polynomial over $\F$.

On an open chain with sites numbered $1,\ldots,L$, write $A=0$, $B=1$
and encode the colors in the Newton polynomial over $\F$,
\begin{equation}\label{eq:newton}
 F_{s,c}(x)=\sum_{j=1}^{L}c_j\prod_{i<j}(x+s_i).
\end{equation}
At any fixed label word $s$, the polynomials multiplying the $c_j$ are
monic, one in each degree from zero to $L-1$, so the coefficients of
$F_{s,c}$ in the monomial basis define an invertible linear map
$\mathcal M_s:c\mapsto F_{s,c}$ on the color space. When two adjacent sites
carry unlike labels ($s_j\ne s_{j+1}$, so $s_{j+1}=s_j+1$ in $\F$),
exchanging them and applying the binary shear
$c_j\mapsto c_j+c_{j+1}$ leaves their combined contribution to
\eqref{eq:newton} unchanged because, over $\F$,
\begin{equation}\label{eq:two-site-invariance}
 c_j+c_{j+1}(x+s_j)=(c_j+c_{j+1})+c_{j+1}(x+s_j+1).
\end{equation}
Every later product in \eqref{eq:newton} contains both exchanged
factors $(x+s_j)(x+s_{j+1})$ and is likewise invariant.

Let $W$ denote the permutation unitary sending $\ket{s,F}$ to its
physical configuration $\ket{s,\mathcal M_s^{-1}F}$. Because every bond gate
$R_{j,j+1}$ preserves $F_{s,c}$, induction along any exchange path in
\eqref{eq:sorting-path} gives $\mathcal M_w U_w=\mathcal M_{w_0}$ within each
fixed-$N_A$ sector, so
\begin{equation}\label{eq:W-vs-G}
 W=\mathcal G(I_{\mathrm{label}}\otimes \mathcal M_{w_0}^{-1}).
\end{equation}
Thus $W$ and the general sorting unitary $\mathcal G$ of
Ref.~\cite{Pozsgay2026Chaotic} coincide up to the fixed,
word-independent color basis change $\mathcal M_{w_0}^{-1}$ at the reference
word $w_0$. In particular, $W$ also decouples the deformed Hamiltonian
on any open interval $\Lambda$:
\begin{equation}\label{eq:common-lift}
 W^\dagger H_{\Delta,\Lambda} W
   = H_{\Delta,\mathrm{label},\Lambda}\otimes I_{\mathrm{col}}.
\end{equation}
More generally, for any charge-conserving label unitary $D$ (meaning
$[D,N_A]=0$), the operator $I_{\mathrm{label}}\otimes \mathcal M_{w_0}^{-1}$
commutes with $D\otimes I_{\mathrm{col}}$ because $\mathcal M_{w_0}$ depends
only on $N_A$. We call the corresponding physical unitary
\begin{equation}\label{eq:shear-lift}
 U=W(D\otimes I_{\mathrm{col}})W^\dagger
  =\mathcal G(D\otimes I_{\mathrm{col}})\mathcal G^\dagger
\end{equation}
the \emph{shear lift} of $D$. Taking
$D=e^{-itH_{\Delta,\mathrm{label},\Lambda}}$ recovers the physical
evolution $e^{-itH_{\Delta,\Lambda}}$.

\section{From transferred charge to color entropy}\label{sec:color}

Number the $2m$ sites of $\Lambda_m$ from $1$ to $2m$, so that the
cut lies at $m|m+1$ and the source $O_\times=\ket{B,0}\bra{A,0}$ sits
at site $m+1$. Consider the shear lift \eqref{eq:shear-lift} of any
charge-conserving label unitary $D$, and write $S_m[D]$ for the
resulting physical operator entropy across $m|m+1$. The entropy bound
proved in this section applies to every such $D$, not only to XXZ time
evolution $D=e^{-itH_{\Delta,\mathrm{label},\Lambda_m}}$.

For the left $A$-label count $N_L=\sum_{j=1}^m\ket{A}\bra{A}_j$, let
$\Pi_h$ denote its eigenprojector at eigenvalue $h$. Starting the
labels in the normalized identity state and measuring $N_L$ before and
after applying $D$ defines an infinite-temperature two-time
measurement (TTM) with joint probabilities
\begin{equation}\label{eq:ttm-finite}
 \Pr\bigl(N_L(0)=h,N_L(t)=k\bigr)
 =2^{-2m}\tr(\Pi_kD\Pi_hD^\dagger),
\end{equation}
where $t$ labels the measurement after applying $D$. Write
$J_{\TTM}=k-h$ for the measured charge transfer and
$J_{\mathrm{abs}}=\E|J_{\TTM}|$ for its first absolute moment, with
the dependence on $m$ and $D$ understood.

\begin{proposition}[Color memory]\label{prop:color}
There is an absolute constant $C$ such that, for every $m\ge2$ and
every charge-conserving label unitary $D$,
\begin{equation}\label{eq:entropy-current}
 S_m[D]\ge(\log2)J_{\mathrm{abs}}-C\log(m+1).
\end{equation}
\end{proposition}

Physically, each exchange of unlike labels across the cut shears the
colors, so a net charge transfer generates exponentially many
distinguishable left--right color patterns. The main obstacle is that,
for a fixed final label outcome, several initial counts $h$ contribute
coherently to the same color amplitude. To prove
Proposition~\ref{prop:color}, we first split the conserved Newton
polynomial across the cut and compute the exact rank and overlaps of
the resulting color states at each initial count, next bound the
entropy of an arbitrary coherent superposition of those states, and
finally use unitarity to identify the averaged label weights with the
TTM transfer \eqref{eq:ttm-finite}.

\subsection{Half-chain factorization, color states, and exact ranks}\label{sec:codes}

Although the global Newton polynomial \eqref{eq:newton} simplifies
amplitudes in the physical chain, transforming to it mixes sites
across the cut and changes entanglement. Applying the Newton
transformation separately within the left half $\{1,\ldots,m\}$ and
the right half $\{m+1,\ldots,2m\}$, by contrast, is local to the
bipartition and preserves the operator entropy.

In \eqref{eq:newton} with $L=2m$, every term associated with a site to
the right of the cut contains all $m$ factors from the left half. For
a left count $h$, their product is
\begin{equation}\label{eq:ph}
 p_h(x)=x^h(x+1)^{m-h}.
\end{equation}
Thus the global polynomial splits as $F=F_L+p_hF_R$, where $F_L$ and
$F_R$ are the Newton polynomials of the two halves. Since
$\deg F_L<m=\deg p_h$, Euclidean division by $p_h$ recovers $F_L$ as
the remainder and $F_R$ as the quotient.

For the initial operator $O_\times$ at site $m+1$, the identity
outside the source enforces equal input ket and bra labels and colors
there. Write $f$ for their common left polynomial and $g$ for their
common polynomial on the last $m-1$ sites. Placing the source directly
next to the cut separates the left and right halves cleanly, and
fixing its color to zero in both ket and bra eliminates the $j=m+1$
term from both right polynomials. Since the label at site $m+1$ is $B$
in the ket and $A$ in the bra, this site simply multiplies the
remaining right polynomial $g$ by $x+1$ in the ket and by $x$ in the
bra. The two conserved global polynomials are therefore
\begin{equation}\label{eq:input-poly}
 F_{\rm k}=f+(x+1)p_hg,\qquad F_{\rm b}=f+xp_hg,
 \qquad \deg f<m,\quad\deg g<m-1.
\end{equation}
For each choice of input labels compatible with the source, the sum
over $f$ and $g$ is uniform, while the label amplitudes have yet to be
summed.

Now fix the final ket and bra label words and denote their left
$A$-counts by $k$ and $l$. The conserved input polynomials are given
by \eqref{eq:input-poly}, but passing to separate half-chain Newton
coordinates at the final cut requires dividing $F_{\rm k}$ by $p_k$
and $F_{\rm b}$ by $p_l$. Set $Q=p_hg$. Because $\deg f<m$, the common
polynomial $f$ adds equally to both remainders. Over $\F$, the
difference of the remainders and the pair of quotients are therefore
\begin{align}
 \mathcal D_{k,l}(Q)&=\remd_{p_k}[(x+1)Q]+\remd_{p_l}[xQ],\\
 \mathcal T_{k,l}(Q)&=\bigl(\quo_{p_k}[(x+1)Q],\quo_{p_l}[xQ]\bigr).
\end{align}
Adding the two division identities over $\F$ gives
\begin{equation}\label{eq:injective-L}
 Q=\mathcal D_{k,l}(Q)+p_k\quo_{p_k}[(x+1)Q]
                   +p_l\quo_{p_l}[xQ].
\end{equation}
Thus $Q\mapsto(\mathcal D_{k,l}(Q),\mathcal T_{k,l}(Q))$ is injective.

The left vectors
\begin{equation}
 \ket{\Phi_v}=2^{-m/2}\sum_{\deg f<m}\ket{f+v,f}
\end{equation}
are orthonormal. At fixed $g$, the two left remainders are
$f+\remd_{p_k}[(x+1)p_hg]$ and $f+\remd_{p_l}[xp_hg]$. Shifting the
summation variable over $\F$ to $f'=f+\remd_{p_l}[xp_hg]$, which
still runs over all polynomials of degree less than $m$, makes the ket
remainder $f'+\mathcal D_{k,l}(p_hg)$ and the bra remainder $f'$. Summing over
$f'$ therefore gives the normalized color state at initial count $h$,
\begin{equation}\label{eq:chi}
 \ket{\chi_h(k,l)}=
 2^{-(m-1)/2}\sum_{\deg g<m-1}
 \ket{\Phi_{\mathcal D_{k,l}(p_hg)}}\otimes\ket{\mathcal T_{k,l}(p_hg)}.
\end{equation}
At fixed $h$ the right coordinate determines $g$. Indeed, if $g$ is
nonzero, $(x+1)p_hg$ has degree at least $m+1$, so its quotient by the
degree-$m$ polynomial $p_k$ is nonzero; linearity then gives
injectivity. Because the right basis vectors are distinct, tracing out
the right half yields a left marginal that is diagonal in the $\Phi_v$
basis and uniform on the binary subspace
\begin{equation}
 \mathcal V_h=\{\mathcal D_{k,l}(p_hg):\deg g<m-1\}.
\end{equation}

To see how the rank and overlaps depend on the initial count $h$, take
$m=2$ and $k=l=1$, where $p_1(x)=x(x+1)$ and
$\mathcal D_{1,1}(Q)=\remd_{p_1}Q$. The two choices of $g$ are $0$ and $1$.
For $h=0$, we have $p_0(x)=(x+1)^2$, so the left differences are $0$
and $\remd_{x(x+1)}[(x+1)^2]=x+1$, while the right coordinates also
distinguish the two choices; the Schmidt probabilities are both $1/2$
and the entropy is $\log 2$. For $h=1$, by contrast, $p_1$ divides
$Q=p_1g$ for both $g$, so $\mathcal D_{1,1}(Q)=0$ and $\ket{\chi_1(1,1)}$ is a
product state with zero entropy. Moreover, the $g=0$ term produces the
same output pair in both states, giving the nonzero overlap
$\langle\chi_0(1,1)|\chi_1(1,1)\rangle=1/2$. Different initial counts
thus yield non-orthogonal color states of different ranks.

\begin{lemma}\label{lem:rank}
The state \eqref{eq:chi} has a flat Schmidt spectrum with $2^{e_h}$
nonzero probabilities, where
\begin{equation}\label{eq:rank}
 e_h=\min\{m-1,\ \max(h,k,l-1)-\min(h,k+1,l)\}.
\end{equation}
For each pair $k,l$, the Gram matrix of the states indexed by $h$ is
\begin{equation}\label{eq:gram}
 G_{hh'}=\langle\chi_h|\chi_{h'}\rangle
        =2^{-\min(|h-h'|,m-1)},\qquad 0\le h,h'\le m.
\end{equation}
For $m\ge2$, uniformly in $m,k,l$,
\begin{equation}\label{eq:gram-bounds}
 \frac1{12}I\le G\le\frac{13}{4}I.
\end{equation}
\end{lemma}

\begin{proof}
The rank formula \eqref{eq:rank} and the flatness of the Schmidt
spectrum follow from computing the kernel of the linear map
$g\mapsto \mathcal D_{k,l}(p_hg)$, which we carry out in
Appendix~\ref{app:rank}.

To obtain the overlap \eqref{eq:gram}, apply the injectivity identity
\eqref{eq:injective-L}: two output pairs coincide exactly when
$p_hg=p_{h'}g'$. A polynomial belonging to both spaces must be a
multiple of $\operatorname{lcm}(p_h,p_{h'})$, which has degree
$m+|h-h'|$. Within the space of polynomials of degree less than
$2m-1$, these common multiples form a subspace of dimension
$\max(m-1-|h-h'|,0)$ (containing only the zero polynomial when
$|h-h'|=m$). Dividing by the $2^{m-1}$ terms in \eqref{eq:chi} yields
\eqref{eq:gram}.

Finally, the Toeplitz matrix $T_{hh'}=2^{-|h-h'|}$ has spectrum in
$[1/3,3]$ because its Fourier symbol is $(3/4)/(5/4-\cos\phi)$. The
Gram matrix $G$ differs from $T$ only at the two opposite corners
$(0,m)$ and $(m,0)$, where $G_{0,m}-T_{0,m}=2^{-(m-1)}-2^{-m}=2^{-m}$.
For $m\ge2$, this perturbation has operator norm $2^{-m}\le1/4$, which
gives \eqref{eq:gram-bounds}.
\end{proof}

\subsection{Entropy at fixed final labels}\label{sec:coherent-fixed}

For fixed final labels, the amplitudes from different initial counts
add coherently. As the $m=2$ example above illustrates, the states
$\ket{\chi_h}$ are neither orthogonal nor of equal rank, so destructive
interference could in principle suppress the entanglement. To retain
the rank contribution in an entropy lower bound, we need an estimate
valid for arbitrary complex coefficients.

\begin{lemma}\label{lem:coherent}
Let $c=(c_0,\ldots,c_m)$, $Z=c^\dagger Gc>0$, and
$E=\diag(e_0,\ldots,e_m)$. Then
\begin{equation}\label{eq:coherent}
 S\left(Z^{-1/2}\sum_hc_h\ket{\chi_h}\right)
 \ge \frac{\log2}{2Z}\,c^\dagger(EG+GE)c-C_0\log(m+1),
\end{equation}
where $C_0$ is independent of $m,k,l,c$.
\end{lemma}

The full proof is given in Appendix~\ref{app:coherent} and rests on
three steps. First, because $g\mapsto \mathcal T_{k,l}(p_hg)$ is injective at
each $h$, every right basis vector couples to at most $m+1$ left
vectors (one per initial count); dephasing the left marginal in the
$\ket{\Phi_v}$ basis can therefore increase its entropy by at most
$\log(m+1)$. Second, Cauchy--Schwarz bounds each diagonal probability
$P(v)$ in terms of the smallest rank exponent compatible with $v$,
namely $e_{\min}(v)=\min_{h:\,v\in\mathcal V_h}e_h$, while the lower
bound in \eqref{eq:gram-bounds} controls the normalization $Z$ even
under destructive interference; this gives $P(v)\le12(m+1)2^{-e_{\min}(v)}$.
Third, a smaller subspace $\mathcal V_a$ occupies only a fraction
$2^{e_a-e_h}$ of $\mathcal V_h$, so a typical $v\in\mathcal V_h$ rarely
falls into a subspace of much smaller rank. The geometric decay of
$G_{hh'}$ preserves this control on the common output pairs of $\chi_h$
and $\chi_{h'}$, keeping the average of $e_{\min}(v)$ within
$O(\log(m+1))$ of the symmetrized rank average in \eqref{eq:coherent}.

\subsection{Recovering the measured charge transfer}\label{sec:current-bridge}

Write $O_{\rm lab}=\ket{B}\bra{A}_{m+1}$ for the label part of the source.
Its squared Hilbert--Schmidt norm in the ordinary trace is
$\tr(O_{\rm lab}^\dagger O_{\rm lab})=2^{2m-1}$, since the source acts as the identity on
the other $2m-1$ label sites. We use its inverse norm to normalize
the label amplitudes,
\begin{equation}\label{eq:Bh}
 B_h=\beta D\Pi_hO_{\rm lab}D^\dagger,\qquad
 \beta=2^{-(2m-1)/2}.
\end{equation}
In separate Newton coordinates for the two output halves, the full
normalized operator vector is
\begin{equation}\label{eq:full-vector}
 \ket{\Psi}=\sum_{\boldsymbol u,\boldsymbol v}
 \ket{\boldsymbol u,\boldsymbol v}_{\rm labels}
 \otimes\sum_h (B_h)_{\boldsymbol u\boldsymbol v}
                    \ket{\chi_h(k,l)},
\end{equation}
where $k=N_L(\boldsymbol u)$ and $l=N_L(\boldsymbol v)$.
For given initial and final labels, the invariant $F$ fixes the color
action. Summing the label amplitudes at initial count $h$ gives the
matrix element of $D\Pi_hO_{\rm lab}D^\dagger$ in \eqref{eq:full-vector}.

\begin{proof}[Proof of Proposition~\ref{prop:color}]
Measure the final ket and bra labels locally on each side of the cut.
Because local projective measurements on the two halves cannot increase
entanglement on average, $S_m[D]$ is bounded below by the average
entropy of the conditional color states. Outcome
$(\boldsymbol u,\boldsymbol v)$ has amplitude vector
$c_h=(B_h)_{\boldsymbol u\boldsymbol v}$ and probability
$Z_{\boldsymbol u\boldsymbol v}=c^\dagger Gc$, with
$\sum_{\boldsymbol u,\boldsymbol v}Z_{\boldsymbol u\boldsymbol v}=1$.
Applying Lemma~\ref{lem:coherent} to each outcome of nonzero
probability and averaging over $(\boldsymbol u,\boldsymbol v)$ cancels
the denominator $Z_{\boldsymbol u\boldsymbol v}$ in \eqref{eq:coherent}
(while outcomes with $Z_{\boldsymbol u\boldsymbol v}=0$ have $c=0$
because $G>0$), giving
\begin{equation}\label{eq:averaged-coherent}
 S_m[D]\ge\frac{\log2}{2}\sum_{\boldsymbol u,\boldsymbol v}
         c^\dagger(EG+GE)c-C_0\log(m+1).
\end{equation}

To evaluate this sum, replace $e_h$ by the simpler range
\begin{equation}\label{eq:range}
 r_h=\max(h,k,l)-\min(h,k,l)
     =\tfrac12\bigl(|h-k|+|h-l|+|k-l|\bigr).
\end{equation}
Writing $a_h=\max(h,k,l-1)-\min(h,k+1,l)$, we have
$r_h-2\le a_h\le r_h$, and since $r_h\le m$ implies $m-1\ge r_h-1$,
Eq.~\eqref{eq:rank} gives $0\le r_h-e_h\le2$. By unitarity and
$\sum_h\Pi_h=I$,
$\sum_{\boldsymbol u,\boldsymbol v,h}|(B_h)_{\boldsymbol u\boldsymbol v}|^2
=\beta^2\tr(O_{\rm lab}^\dagger O_{\rm lab})=1$. Combined with $\|G\|\le13/4$ from
\eqref{eq:gram-bounds}, replacing $E$ by $\tilde E=\diag(r_0,\ldots,r_m)$
changes the sum in \eqref{eq:averaged-coherent} by at most $O(1)$.

Substituting \eqref{eq:range} into the symmetrized quadratic form
splits it into three pieces:
\begin{equation}\label{eq:three-pieces}
 \frac12\sum_{\boldsymbol u,\boldsymbol v}
 c^\dagger(\tilde EG+G\tilde E)c
 =\frac14\sum_{\boldsymbol u,\boldsymbol v}\sum_{h,h'}
  \overline{(B_h)_{\boldsymbol u\boldsymbol v}}
  (B_{h'})_{\boldsymbol u\boldsymbol v}G_{hh'}
  \Bigl[(|h-k|+|h'-k|)+(|h-l|+|h'-l|)+2|k-l|\Bigr].
\end{equation}
Consider first the ket and bra weights $|h-k|$ and $|h-l|$, each of
which depends on the final labels of only one copy. Since the source
acts in the right half, the left-count projectors commute with $O_{\rm lab}$,
and unitarity gives
\begin{align}
 B_hB_{h'}^\dagger
 &=\delta_{hh'}\beta^2D\Pi_hP_{B,m+1}D^\dagger,\\
 B_h^\dagger B_{h'}
 &=\delta_{hh'}\beta^2D\Pi_hP_{A,m+1}D^\dagger.
 \label{eq:orthogonal-products}
\end{align}
For the ket term in \eqref{eq:three-pieces}, fix $\boldsymbol u$ and
sum over $\boldsymbol v$. Neither $|h-k|+|h'-k|$ nor $G_{hh'}$ depends
on $\boldsymbol v$, the latter because the Gram matrix in
\eqref{eq:gram} is independent of $k,l$. Summing
$\overline{(B_h)_{\boldsymbol u\boldsymbol v}}(B_{h'})_{\boldsymbol u\boldsymbol v}$
over the bra words gives the $\boldsymbol u$ diagonal entry of
$B_{h'}B_h^\dagger$. By \eqref{eq:orthogonal-products}, only $h=h'$
survives, with $G_{hh}=1$, and the factor $2|h-k|/4=|h-k|/2$ combines
with $\beta^2=2^{-(2m-1)}$ to yield
\[
 \frac12\sum_{\boldsymbol u,\boldsymbol v,h}|h-k|\,
      |(B_h)_{\boldsymbol u\boldsymbol v}|^2
 =\sum_{h,k}|h-k|\cdot2^{-2m}
  \tr\bigl(\Pi_kD\Pi_hP_{B,m+1}D^\dagger\bigr).
\]
This is one half of the conditional first absolute moment in the TTM
experiment with initial label $B$ at the source (since the conditioned
initial state is $2^{-(2m-1)}P_{B,m+1}$). The bra term similarly uses
$B_h^\dagger B_{h'}$ and yields one half of the moment conditioned on
initial label $A$. Adding the two terms uses $P_{B,m+1}+P_{A,m+1}=I$
and recovers $J_{\mathrm{abs}}$ in \eqref{eq:ttm-finite}.

Finally, the weight $|k-l|$ in \eqref{eq:three-pieces} is independent
of $h$ and $h'$, so the $h,h'$ sum simply produces
$Z_{\boldsymbol u\boldsymbol v}=c^\dagger Gc$. Its contribution is
therefore $\frac12Q_{\mathrm{abs}}$, where
\begin{equation}
 Q_{\mathrm{abs}}=\sum_{\boldsymbol u,\boldsymbol v}
            Z_{\boldsymbol u\boldsymbol v}|k-l|\ge0
\end{equation}
is the mean absolute difference between the final ket and bra charges.
Inserting both contributions into \eqref{eq:averaged-coherent} yields
\begin{equation}\label{eq:strong-bridge}
 S_m[D]\ge(\log2)
       \left(J_{\mathrm{abs}}+\tfrac12Q_{\mathrm{abs}}\right)
       -C_1\log(m+1),
\end{equation}
where the $O(1)$ replacement error has been absorbed into
$C_1\log(m+1)$ for $m\ge2$. Dropping the nonnegative term
$Q_{\mathrm{abs}}/2$ proves Proposition~\ref{prop:color}.
\end{proof}
Physically, the exponential number of distinguishable color
configurations produces the term linear in the transferred count,
while interference among the $m+1$ initial counts costs at most
$O(\log(m+1))$ in this bound.

\section{Moments of the measured charge transfer}\label{sec:moments}

Proposition~\ref{prop:color} requires a lower bound on the first
absolute moment $J_{\mathrm{abs}}$. At infinite temperature, even
ballistic spin transport across a cut produces a variance scaling as
$m_2\sim t$ (since charge fluctuations in a region of size $O(t)$ have
typical scale $\sqrt t$), rather than a ballistic drift of order $t$.
However, a large variance alone does not guarantee a large first
moment, because rare, large transfers could dominate $m_2$ while
contributing little to $J_{\mathrm{abs}}$. On the finite open chain of
Section~\ref{sec:color}, the infinite-temperature charge marginals
supply a fourth-moment upper bound that rules out this possibility.

Write $m_p=\E J_{\TTM}^p$ and $\tau(A)=2^{-2m}\tr A$ on the label
space. Expanding $(k-h)^2$ in \eqref{eq:ttm-finite} and summing
over both counts gives $m_2=2\tau(N_L^2)-2\tau(D^\dagger N_LD\,N_L)$.
The same expression follows by expanding the square of the
change operator, since the two orders of its mixed product have
equal trace. Unitary invariance of the trace also gives
$\tau(D^\dagger N_LD)=\tau(N_L)$. Thus
\begin{equation}\label{eq:moment-two}
 \E J_{\TTM}=0,\qquad
 m_2=\tau\bigl((K_m^{\rm open})^2\bigr),\qquad
 K_m^{\rm open}=D^\dagger N_LD-N_L.
\end{equation}
At fourth order the noncommutativity of $D^\dagger N_LD$ and $N_L$
can make $m_4$ differ from $\tau((K_m^{\rm open})^4)$.
We estimate $m_4$ directly from the two measurement outcomes.

The initial charge has distribution $\operatorname{Bin}(m,1/2)$ in
the normalized identity state. Unitarity preserves this state, so the
final charge has the same marginal, regardless of the correlation
between the outcomes. Each marginal satisfies
\begin{equation}
 \E(N_L-m/2)^2=m/4,\qquad
 \E(N_L-m/2)^4=(3m^2-2m)/16.
\end{equation}
For the centered outcomes $u$ and $v$, the inequalities
$(u-v)^2\le2(u^2+v^2)$ and $(u-v)^4\le8(u^4+v^4)$ give
\begin{equation}\label{eq:thermal-moments}
 m_2\le m,\qquad m_4\le3m^2-2m.
\end{equation}
For $m_4>0$, H\"older's inequality applied to
$|J_{\TTM}|^2=|J_{\TTM}|^{2/3}|J_{\TTM}|^{4/3}$ with exponents $3/2$
and $3$, together with Cauchy--Schwarz, gives
\begin{equation}\label{eq:holder}
 \frac{m_2^{3/2}}{m_4^{1/2}}
 \le J_{\mathrm{abs}}\le\sqrt{m_2}.
\end{equation}
If $m_4=0$, the measured transfer vanishes with probability one.

\begin{proposition}[Finite-volume transport criterion]\label{prop:moments}
Suppose that a family of evolutions $D(t)$ on $2m(t)$ sites has
$m(t)=O(1+t)$ and $\tau((K_{m(t)}^{\rm open}(t))^2)\ge c_2t$
for all sufficiently large $t$, with $c_2>0$. Then
\begin{equation}\label{eq:moments}
 c_2t\le m_2(t)\le C_2t,\qquad m_4(t)\le C_4t^2,
 \qquad J_{\mathrm{abs}}(t)=\Theta(\sqrt t).
\end{equation}
For the shear lift, Proposition~\ref{prop:color} consequently gives
$S_{m(t)}[D(t)]\ge c\sqrt t-C\log(t+1)$, with $c>0$.
\end{proposition}

\begin{proof}
Since $m(t)=O(1+t)$, the marginal estimates \eqref{eq:thermal-moments}
immediately give $m_2(t)\le C_2t$ and $m_4(t)\le C_4t^2$ for large $t$.
In particular, $m(t)\ge m_2(t)\ge c_2t\ge2$ for sufficiently large $t$.
Combining the assumed lower bound $m_2(t)\ge c_2t$ with
$m_4(t)\le C_4t^2$ in \eqref{eq:holder} yields
$J_{\mathrm{abs}}(t)=\Theta(\sqrt t)$. Substituting this scaling and
$m(t)=O(1+t)$ into Proposition~\ref{prop:color} gives the claimed
entropy bound.
\end{proof}
Notably, these moment estimates suffice without invoking a central
limit theorem for the transferred charge.

\section{XXZ transport and the thermodynamic limit}\label{sec:hamilton}

To satisfy the variance hypothesis of Proposition~\ref{prop:moments},
we estimate the squared norm per site of the spatial sum of integrated
XXZ currents. For a zero-mean family of one-site translates $A_x$ with
summable correlations, let $\tau$ denote the infinite-temperature
product trace and define
\begin{equation}\label{eq:density-norm}
 \|A\|_{\mathrm{dens}}^2
 =\sum_x\tau(A_0^\dagger A_x)
 =\lim_{N\to\infty}\frac1N\tau\left[
       \left(\sum_{x=1}^N A_x\right)^\dagger
       \left(\sum_{x=1}^N A_x\right)\right].
\end{equation}
We first establish Lieb--Robinson locality and exponential covariance
decay for the integrated cut current $K_x(t)$. We then use a
quasilocal conserved charge on periodic XXZ chains to prove an
order-$t^2$ lower bound on $\|K(t)\|_{\mathrm{dens}}^2$, extract from
it an order-$t$ one-cut variance on open chains, and finally pass to
the thermodynamic limit of the physical operator entropy.

\subsection{Integrated cut current and Lieb--Robinson covariance decay}\label{sec:ham-lr}

Drop the constant in \eqref{eq:hamiltonian-label} and switch to the
Heisenberg evolution
$\alpha_t(A)=e^{itH_{\Delta,\mathrm{label}}}Ae^{-itH_{\Delta,\mathrm{label}}}$,
which matches $D^\dagger AD$ for $D=e^{-itH_{\Delta,\mathrm{label}}}$.
For the local charge $q_j=(1+\sigma_j^z)/2$, the continuity equation is
\begin{equation}\label{eq:ham-current}
 \frac{d}{dt}\alpha_t(q_j)=\alpha_t(j_{j-1}-j_j),\qquad
 j_j=i(\sigma_j^+\sigma_{j+1}^-
             -\sigma_j^-\sigma_{j+1}^+).
\end{equation}
Here $j_x$ is the rightward current of $A$ labels through $x|x+1$.
On an open interval $\Lambda_m$, summing \eqref{eq:ham-current} over
the left half gives $K_m^{\rm open}(t)=\alpha_t^{(m)}(N_L)-N_L
=-\int_0^t\alpha_s^{(m)}(j_0)\,ds$, which motivates defining the
infinite-chain integrated cut current
\begin{equation}\label{eq:ham-K}
 K_x(t)=-\int_0^t\alpha_s(j_x)\,ds.
\end{equation}
It has zero trace and satisfies $\|K_x(t)\|\le t\|j_x\|$; the minus
sign accounts for charge leaving the left half and drops out of the
squared density norm.

For a bounded finite-range interaction, the Lieb--Robinson estimates
of Ref.~\cite{NOS2006} approximate $\alpha_s(j_x)$ by an operator
supported within distance $r$ of the cut with operator-norm error
$C e^{-\mu(r-vs)}$. Taking the conditional expectation onto this
interval (the normalized partial trace over its complement tensored
with the identity) preserves the zero trace of the current. Time
integration then gives a zero-mean approximation $K_x^{[r]}(t)$ with
\begin{equation}\label{eq:ham-current-tail}
 \|K_x(t)-K_x^{[r]}(t)\|
 \le C(1+t)e^{-\mu(r-vt)},\qquad
 \|K_x^{[r]}(t)\|\le Ct,
\end{equation}
where the constants absorb the fixed two-site support of $j_x$ and can
be chosen uniformly on compact intervals of $\Delta$.

For distant cuts at $0$ and $x$, choose $r=|x|/2-O(1)$ so that the
approximation intervals are disjoint. On disjoint intervals the
product trace factorizes, so the approximants have zero covariance,
and bounding the two replacement errors by \eqref{eq:ham-current-tail}
yields
\begin{equation}\label{eq:ham-covariance-tail}
 |\tau(K_0(t)K_x(t))|
 \le Ct(1+t)e^{-\mu(|x|/2-vt)}.
\end{equation}
The same argument on a periodic label chain of length $N$ replaces
$|x|$ by the shorter ring distance with length-independent constants;
since at most two cuts lie at any given ring distance from $0$, the
covariance tail is uniformly summable in $N$ at fixed $t$ and
uniformly summable on compact intervals of $\Delta$.

\subsection{Conserved current component and the finite-chain variance}\label{sec:ham-mazur}

Throughout this subsection we use the normalized Hilbert--Schmidt inner
product $\langle A,B\rangle=\tau_N(A^\dagger B)$ and norm
$\|A\|_{2,\tau}^2=\tau_N(A^\dagger A)$ on periodic label chains of length
$N$. For rational angles $\gamma=\ell\pi/m_0$ with coprime integers
$1\le\ell<m_0$ (so $m_0\ge2$), the periodic chain possesses the exactly
conserved quasilocal charge $Y_N(\pi/2)$ of Ref.~\cite{Prosen2014},
Eqs.~(46)--(47). Because the Hamiltonian there is twice ours, this
rescaling preserves conservation. Using the full non-Hermitian charge,
Eq.~(87) of Ref.~\cite{Prosen2014} expresses its norm per site in terms
of the kernel in Eq.~(96),
\begin{equation}\label{eq:ham-kernel}
 \mathcal K(\varphi,\varphi')
 =-\frac{\sin\varphi\sin\varphi'}{2\sin^2\gamma}
   \frac{\sin[(m_0-1)(\varphi+\varphi')]}
        {\sin[m_0(\varphi+\varphi')]}.
\end{equation}
Evaluating the removable limit at $\varphi=\varphi'=\pi/2$ gives
\begin{equation}\label{eq:ham-charge-norm}
 \kappa_{m_0}:=\lim_{N\to\infty}\frac{\|Y_N(\pi/2)\|_{2,\tau}^2}{N}
 =\frac{m_0-1}{2m_0\sin^2\gamma}.
\end{equation}
The periodic expansion in Eq.~(50) of Ref.~\cite{Prosen2014} uses the
local densities following Eq.~(33), in which the range-two bulk density
$\sigma_j^-\sigma_{j+1}^+$ enters with unit coefficient. On any bond,
only this range-two density overlaps with the local current $j_j$,
since longer densities carry a traceless endpoint outside that bond at
any fixed range, while terms of range comparable to $N$ and the
finite-size remainder have vanishing overlap per site by
quasilocality. For the total periodic current
$\mathcal J_N=\sum_j j_j$, the normalized two-site trace
$\tau((\sigma^+\sigma^-)(\sigma^-\sigma^+))=1/4$ therefore yields
\begin{equation}\label{eq:ham-overlap}
 \lim_{N\to\infty}\frac{|\langle Y_N(\pi/2),\mathcal J_N\rangle|}{N}
 =\frac14,
\end{equation}
where the modulus is independent of the orientation of the charge.

Let $\overline{\mathcal J}_{N,t}=t^{-1}\int_0^t
\alpha_s^{(N)}(\mathcal J_N)\,ds$ on the periodic label chain, and
let $K_{x,N}(t)$ be the integrated cut current \eqref{eq:ham-K}
under the same periodic dynamics $\alpha_s^{(N)}$.
By translation invariance, the squared norm per site expands as a sum
over relative cut positions:
\[
 \frac{\|\overline{\mathcal J}_{N,t}\|_{2,\tau}^2}{N}
 =\frac{1}{t^2}\sum_{x\in\mathbb Z_N}\tau_N\bigl(K_{0,N}(t)K_{x,N}(t)\bigr).
\]
At fixed $t$, each fixed-separation covariance converges to its
infinite-chain value by Lieb--Robinson locality, and the periodic
version of \eqref{eq:ham-covariance-tail} gives uniformly summable
tails in $N$. Hence the $N\to\infty$ limit of this squared norm per
site equals $\|K(t)/t\|_{\mathrm{dens}}^2$.

Because $Y_N(\pi/2)$ is conserved, its overlap with the current is
unchanged by time averaging. Applying Cauchy--Schwarz on the finite
chain bounds $\|\overline{\mathcal J}_{N,t}\|_{2,\tau}^2/N$ from below by
$(|\langle Y_N(\pi/2),\mathcal J_N\rangle|/N)^2 / (\|Y_N(\pi/2)\|_{2,\tau}^2/N)$.
Passing to $N\to\infty$ via \eqref{eq:ham-charge-norm} and
\eqref{eq:ham-overlap} gives
\begin{align}\label{eq:ham-mazur}
 \mathcal A_t(\Delta):=\|K(t)/t\|_{\mathrm{dens}}^2
 &\ge\frac{1}{16\kappa_{m_0}}
 =\frac{m_0\sin^2\gamma}{8(m_0-1)}
 \ge\frac{1-\Delta^2}{8}.
\end{align}
Note that the density norm fixes this normalization directly, without
an inverse-temperature factor or a Drude-weight prefactor; also, while
the conserved charge is quasilocal only in the normalized
Hilbert--Schmidt norm, all operator-norm locality estimates in this
section involve only the strictly local current $j_x$.

Unlike the $t\to\infty$ Drude weight of the XXZ chain, the fixed-time
average $\mathcal A_t(\Delta)$ is continuous in $\Delta$ for every fixed $t>0$.
Indeed, each finite-separation covariance $\tau(K_0(t)K_x(t))$ is
continuous in $\Delta$ (as a uniform limit of finite-interval matrix
exponentials), and the tail bound \eqref{eq:ham-covariance-tail} is
uniformly summable on compact intervals of $\Delta$. Because the final
lower bound in \eqref{eq:ham-mazur} is independent of both $m_0$ and
$t$, density of the rational angles $\ell\pi/m_0$ extends it to all
irrational $\gamma/\pi$, yielding
\begin{equation}\label{eq:extensive-ballistic}
 \|K(t)\|_{\mathrm{dens}}^2\ge d\,t^2,\qquad d=\frac{1-\Delta^2}{8}>0,
\end{equation}
throughout $-1<\Delta<1$.

We now extract the one-cut variance from \eqref{eq:extensive-ballistic}.
Set $r_*(t)=\lceil a_0(1+t)\rceil$ with $a_0>2v$. By
\eqref{eq:ham-covariance-tail}, the sum over $|x|>r_*(t)$ is
exponentially small at large $t$, while by translation invariance and
Cauchy--Schwarz each of the remaining $2r_*(t)+1$ covariances has
magnitude at most $\tau(K_0(t)^2)$. Inserting these estimates into
\eqref{eq:extensive-ballistic} gives
\begin{equation}\label{eq:ham-variance-infinite}
 dt^2\le(2r_*(t)+1)\tau(K_0(t)^2)
      +Ct(1+t)e^{-\mu(r_*(t)/2-vt)},
 \qquad \tau(K_0(t)^2)\ge c_2t
\end{equation}
for all sufficiently large $t$.

Finally, return to the balanced open interval $\Lambda_m$, with the
cut at $0|1$ and the source at $1$. Write
$D_m=e^{-itH_{\Delta,\mathrm{label},\Lambda_m}}$ and
$K_m^{\rm open}(t)=D_m^\dagger N_LD_m-N_L$. This finite-chain
operator and the infinite-chain $K_0(t)$ integrate the same local
current with the two respective dynamics. Extending finite-chain
operators by the identity, the Lieb--Robinson boundary estimate gives
\begin{align}
 \|K_m^{\rm open}(t)-K_0(t)\|&\le C(1+t)e^{-\mu(m-vt)},\\
 \bigl|\tau((K_m^{\rm open}(t))^2)-\tau(K_0(t)^2)\bigr|
 &\le Ct(1+t)e^{-\mu(m-vt)}.\label{eq:ham-variance-finite}
\end{align}
Choose $m(t)=\lceil a(1+t)\rceil$ with $a$ greater than the label
Lieb--Robinson velocity $v$. By \eqref{eq:ham-variance-infinite} and
\eqref{eq:ham-variance-finite},
$\tau((K_{m(t)}^{\rm open}(t))^2)\ge c'_2t$ for sufficiently large
$t$. On this same open chain the two measured charges satisfy the
fourth-moment bound of Section~\ref{sec:moments}, so
Proposition~\ref{prop:moments} gives
$J_{\mathrm{abs},m(t)}=\Theta(\sqrt t)$ and the corresponding lower
bound on the finite-volume physical operator entropy $S_{m(t)}(t)$.

\subsection{Thermodynamic limit of the operator entropy}\label{sec:ham-entropy}

Entropy continuity depends on the Hilbert-space dimension. To control
that dependence we compare consecutive open intervals, estimating
their entropy difference before summing over sizes.

Let $\ket{\Psi_m(t)}$ be the normalized physical operator vector on
$\Lambda_m$, with entropy $S_m(t)=S_m[D_m]$. Embed it into
$\Lambda_{m+1}$ by adjoining a normalized identity vector at each
end. The two added factors lie on opposite sides of the cut and leave
the entropy unchanged. The physical interaction is bounded and
nearest-neighbor, so its boundary truncation estimate gives
\begin{equation}\label{eq:ham-vector-tail}
 \|\Psi_{m+1}(t)-\Psi_m(t)\otimes\iota_{\rm ends}\|_2
 \le\varepsilon_m(t):=C(1+t)e^{-\mu(m-v_*t)}.
\end{equation}
The boundary estimate first bounds the difference of the evolved
operators in operator norm, which dominates their normalized
Hilbert--Schmidt distance. Since the normalized Hilbert--Schmidt norm
of the source is $1/2$ at every volume, passing to unit vectors costs a
volume-independent factor.

Since two unit vectors within $\ell^2$ distance $\varepsilon_m(t)$
determine pure states within trace distance $\varepsilon_m(t)$,
contractivity under partial trace puts the left reduced states within
trace distance $\varepsilon_m(t)$ as well. Their common space in the
larger interval has dimension $16^{m+1}$, since each doubled physical
site has dimension $16$. For $\varepsilon_m\le1/2$, the sharp
entropy-continuity inequality of Ref.~\cite{Audenaert2007} therefore
gives
\begin{equation}\label{eq:ham-entropy-step}
 |S_{m+1}(t)-S_m(t)|
 \le(m+1)(\log16)\varepsilon_m(t)+h_2(\varepsilon_m(t)),
\end{equation}
where $h_2$ is the binary entropy. At each fixed $t\ge0$ the
right-hand side is summable in $m$, so the thermodynamic limit
$S_{\op}(t)=\lim_{m\to\infty}S_m(t)$ exists and is finite. Summing
\eqref{eq:ham-entropy-step} using
$h_2(\varepsilon)\le\varepsilon(1-\log\varepsilon)$ yields
\begin{equation}\label{eq:ham-entropy-tail}
 |S_{\op}(t)-S_m(t)|
 \le C(1+t)(m+t+1)e^{-\mu(m-v_*t)}
\end{equation}
for all $m$ outside the light cone with $\varepsilon_m(t)\le1/2$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Existence and finiteness of $S_{\op}(t)$ at every $t\ge0$ follow from
\eqref{eq:ham-entropy-step}. To prove \eqref{eq:main-hamilton}, choose
$a>\max(v,v_*)$ and set $m(t)=\lceil a(1+t)\rceil$. For all
sufficiently large $t$, the tail bound \eqref{eq:ham-entropy-tail}
makes $S_{m(t)}(t)$ an exponentially accurate approximation to
$S_{\op}(t)$, while Section~\ref{sec:ham-mazur} and
Proposition~\ref{prop:moments} give
$S_{m(t)}(t)\ge c_\Delta\sqrt t-C\log(t+1)$ with $c_\Delta>0$.
Combining the two estimates yields \eqref{eq:main-hamilton} for all
$t\ge t_0$. Since $S_{\op}(t)\ge0$ and $\log(t+1)\ge\log2>0$ on
$1\le t\le t_0$, increasing $C_\Delta$ covers the remaining compact
interval and completes the proof.
\end{proof}

\begin{remark}
The limit $S_{\op}(t)=\lim_{m\to\infty}S_m(t)$ also coincides with the
cut entropy $S_{\rm cut}$ of the infinite-volume operator vector
$\ket{\Psi_\infty(t)}$. Indeed, because \eqref{eq:ham-vector-tail} is
summable in $m$, the embedded vectors $\ket{\Psi_m(t)}$ converge in
norm in the doubled infinite-chain Hilbert space based on the product
of local identity vectors. Lower semicontinuity of von Neumann entropy
gives $S_{\rm cut}\le\lim_{m\to\infty}S_m(t)$. Conversely, let
$\rho_{\mathcal L_m\mathcal R_m}$ be the restriction of the infinite
pure state $\ket{\Psi_\infty(t)}\bra{\Psi_\infty(t)}$ to $\Lambda_m$.
Monotonicity of mutual information under partial trace bounds
\[
 I(\mathcal L_m:\mathcal R_m)\le I(\mathcal L_\infty:\mathcal R_\infty)
 =2S_{\rm cut}.
\]
At fixed $t$, summing \eqref{eq:ham-vector-tail} puts
$\rho_{\mathcal L_m\mathcal R_m}$ exponentially close in trace
distance to $\ket{\Psi_m(t)}\bra{\Psi_m(t)}$. Applying entropy
continuity on $\Lambda_m$ and on each half gives
$I(\mathcal L_m:\mathcal R_m)=2S_m(t)+o(1)$ as $m\to\infty$, which
proves the reverse inequality $S_{\rm cut}\ge\lim_{m\to\infty}S_m(t)$.
\end{remark}

\subsection{Hermitian one-site observable}\label{sec:hermitian}

The matrix unit $O_\times$ fixes the direction of the label change
at the source. A charge rotation relates the two directions and
lets us pass from this matrix unit to a Hermitian observable.

\begin{corollary}\label{cor:hermitian}
For the one-site observable
$O_{\mathrm H}=(O_\times+O_\times^\dagger)/\sqrt2$,
the thermodynamic entropy exists and is finite at fixed $t$.
It obeys \eqref{eq:main-hamilton} with the same $c_\Delta$ and
a possibly larger $C_\Delta$.
\end{corollary}

\begin{proof}
On $\Lambda_m$, let $\Psi_-$ and $\Psi_+$ be the normalized operator
vectors obtained by evolving $O_\times$ and $O_\times^\dagger$,
respectively. They have opposite charges under conjugation by
$e^{i\theta N_A}$, where $N_A$ is the total number of $A$ labels, so
they are orthogonal. Adjoint conjugates the vector coefficients and
exchanges the ket and bra on both halves. It therefore preserves
the Schmidt probabilities, and the two vectors both have entropy
$S_m(t)$.

The Hermitian source gives $(\Psi_-+\Psi_+)/\sqrt2$, since the
matrix unit and its adjoint have equal norms. At $\theta=\pi/2$,
$\Psi_-$ and $\Psi_+$ acquire phases $-i$ and $i$, respectively, so
up to an overall phase the charge rotation maps the plus
superposition to $(\Psi_--\Psi_+)/\sqrt2$. Because this unitary
factorizes across the cut, both superpositions share the same entropy
$S_m^{\mathrm H}(t)$. Moreover, averaging their left marginals
cancels the cross terms and produces the equal mixture of the left
marginals of $\Psi_-$ and $\Psi_+$. For any equal mixture of two
states, the von Neumann entropy lies between the mean entropy of its
components and that mean plus $\log 2$. Applying this pair of bounds
to both decompositions of the same mixture gives
\[
 \bigl|S_m^{\mathrm H}(t)-S_m(t)\bigr|\le\log 2 .
\]
Finally, the boundary estimate of Section~\ref{sec:ham-entropy}
applies equally to the local observable $O_{\mathrm H}$ with a
volume-independent source norm, establishing the thermodynamic
entropy at each fixed $t$. Taking $m\to\infty$ in the comparison and
invoking Theorem~\ref{thm:main} proves the bound, with $\log 2$
absorbed into $C_\Delta\log(t+1)$ for $t\ge1$.
\end{proof}

\section{Conclusion}

In this homogeneous Hamiltonian, the operator entanglement of an
initially one-site observable grows at least as fast as $\sqrt t$
throughout the easy-plane regime. The color bound underlying this
result holds for the shear lift of any charge-conserving label
unitary. It relates the entropy to the mean absolute change of a
half-chain label count even when the label amplitudes interfere.
Applying the bound to other label dynamics therefore requires
information about that dynamics' charge-transfer statistics.

At the free-fermion label point $\Delta=0$, the total label current on
a periodic chain is itself conserved. Its squared norm per site is
$1/2$ in the normalization of \eqref{eq:ham-current}. The basis
change to free labels still crosses the cut and generally turns a
local physical source into a nonlocal operator on labels and colors.
The same color-entropy bound thus applies even when the labels are
free.

A matching upper bound and the leading entropy coefficient remain
open. The finite-volume color inequality continues to hold at
$\Delta=\pm1$ and in the easy-axis regime. An extension of the entropy
theorem to these regimes requires an independent lower bound on
absolute charge transfer, since the current estimate
\eqref{eq:ham-mazur} vanishes at the isotropic endpoints.

\section*{Acknowledgments}

We thank Toma\v{z} Prosen for useful discussions.

This work was supported by the National Research, Development and Innovation Office (NKFIH, Hungary)
under Grants K-145904 and 2026-4.1.1-MISSZI\'OK-2026-00005.

\section*{Use of AI tools}

The human author conceived the research project and proposed the quantum
deformation of the brickwork circuit gate. ChatGPT 6 Astra and ChatGPT 6.2 Sol
carried out all calculations. We used the Academic Writing
Skill~\cite{Schrimpff2026AcademicWriting} and Gemini 4 Neon for editing
and structuring the manuscript, with human review of the text.

\appendix
\section{Kernel of the color difference map}\label{app:rank}

\begin{proof}[Proof of the rank formula in Lemma~\ref{lem:rank}]
Set $Q=p_hg$. The kernel condition $\mathcal D_{k,l}(Q)=0$ identifies the two
remainders:
\begin{equation}\label{eq:common-rem}
 \remd_{p_k}[(x+1)Q]=\remd_{p_l}[xQ]=f_0,\qquad\deg f_0<m.
\end{equation}
We first show that $f_0=0$ for all $k,l$. If $k=l$, adding the two
division identities over $\F$ cancels $f_0$ and gives $p_k\mid Q$,
whence both remainders vanish.

For $k>l$, let $n=k-l$ and $p_{\gcd}=\gcd(p_k,p_l)=x^l(x+1)^{m-k}$.
Adding the two division identities in \eqref{eq:common-rem} gives
$p_{\gcd}\mid Q$, and either identity then forces $p_{\gcd}\mid f_0$.
Dividing by $p_{\gcd}$ and writing $q=Q/p_{\gcd}$, $d=f_0/p_{\gcd}$
yields polynomials with $\deg d<n$ and
\begin{equation}
 d=\remd_{x^n}[(x+1)q]
  =\remd_{(x+1)^n}[xq].
\end{equation}
Write $(a)_+=\max(a,0)$. Since $p_{\gcd}\mid Q=p_hg$, the quotient
$q=x^{h-l}(x+1)^{k-h}g$ is a polynomial whose root orders at $0$ and
$1$ are at least $(h-l)_+$ and $(k-h)_+$, respectively. Taking the
remainders in the display therefore gives root orders of $d$ at least
$\min((h-l)_+,n)$ at $0$ and $\min((k-h)_+,n)$ at $1$. Checking the
three ranges $h\le l$, $l<h<k$, and $h\ge k$ shows that their sum is
always at least $n$. Since $\deg d<n$, it follows that $d=0$.

For $k<l$, take $n=l-k$ and $p_{\gcd}=x^k(x+1)^{m-l}$. The same divisions
give polynomials $q=Q/p_{\gcd}$ and $d=f_0/p_{\gcd}$ with $\deg d<n$ and
\begin{equation}
 d=\remd_{(x+1)^n}[(x+1)q]
  =\remd_{x^n}[xq].
\end{equation}
Because of the extra factors $x$ and $x+1$, the root orders of $d$ are
at least $\min((h-k)_++1,n)$ at $0$ and $\min((l-h)_++1,n)$ at $1$,
whose sum is again at least $n$. Thus $d=0$, proving $f_0=0$ for all
$k,l$.

The two zero remainders mean that $p_k\mid(x+1)p_hg$ and
$p_l\mid xp_hg$, or equivalently
\begin{equation}
 x^\alpha(x+1)^\beta\mid g,\qquad
 \alpha=\max(k-h,l-h-1,0),\quad
 \beta=\max(h-k-1,h-l,0).
\end{equation}
In the $(m-1)$-dimensional space of polynomials of degree less than
$m-1$, these multiples form a kernel of dimension
$\max(m-1-\alpha-\beta,0)$. Since
\begin{equation}
 \alpha+\beta=\max(h,k,l-1)-\min(h,k+1,l),
\end{equation}
rank--nullity gives \eqref{eq:rank}. Because $g\mapsto \mathcal D_{k,l}(p_hg)$
is linear, every point in its image has the same number of preimages,
which proves flatness of the Schmidt spectrum.
\end{proof}

\section{Entropy of a coherent sum of color states}\label{app:coherent}

\begin{proof}[Proof of Lemma~\ref{lem:coherent}]
Set $M=m+1$. In the common left basis $\ket{\Phi_v}$, each state
$\chi_h$ has amplitude $2^{-(m-1)/2}$ on $2^{m-1}$ pairs $(v,w)$,
with a distinct right coordinate $w$ for each pair at fixed $h$, and
its left marginal is uniform over the $2^{e_h}$ elements of
$\mathcal V_h$.

Let $\psi=Z^{-1/2}\sum_hc_h\chi_h$, $\rho_L=\tr_R\ket\psi\bra\psi$,
and $P(v)=\langle\Phi_v|\rho_L|\Phi_v\rangle$. For each right
coordinate $w$, the column of $\psi$ has support on at most $M$ left
vectors (at most one from each $h$). Tracing over $w$ expresses
$\rho_L$ as a mixture of the normalized nonzero columns. The relative
entropy of coherence of $\rho_L$ in this basis is $H(P)-S(\rho_L)$,
where $H(P)$ is the Shannon entropy of the diagonal probabilities. For
any pure column supported on at most $M$ basis states this quantity is
at most $\log M$, so convexity of the relative entropy of
coherence~\cite{BaumgratzCramerPlenio2014} gives the same bound for
the mixture:
\begin{equation}\label{eq:coherence-cost}
 S(\rho_L)\ge H(P)-\log M.
\end{equation}

Next, a left color pattern $v$ can belong to several subspaces
$\mathcal V_h$. Its probability is controlled by the smallest
compatible rank exponent, so on the union $\bigcup_h\mathcal V_h$ we
define
\begin{equation}
 e_{\min}(v)=\min_{h:\,v\in\mathcal V_h}e_h.
\end{equation}
Writing the amplitudes as
$\psi_{v,w}=Z^{-1/2}\sum_{h=0}^mc_h(\chi_h)_{v,w}$ and applying
Cauchy--Schwarz over $h$ in each right column $w$ before summing over
$w$ gives
\begin{align}
 P(v)&\le\frac{M}{Z}\sum_h|c_h|^2
                   2^{-e_h}\id_{v\in\mathcal V_h}\\
     &\le\frac{M\|c\|^2}{Z}\,2^{-e_{\min}(v)}
      \le12M\,2^{-e_{\min}(v)},
\end{align}
where the last step uses $Z=c^\dagger Gc\ge\|c\|^2/12$ from
\eqref{eq:gram-bounds}. Taking $-\log$ and averaging against $P(v)$
gives
\begin{equation}\label{eq:diagonal-energy}
 H(P)\ge(\log2)\sum_vP(v)e_{\min}(v)-\log(12M).
\end{equation}

We now bound the loss from replacing each $e_h$ by the minimum
exponent $e_{\min}(v)$. Regard $e_{\min}$ as the diagonal operator
with entries $e_{\min}(v)$ and set
$V_{hh'}=\langle\chi_h|e_{\min}\otimes I|\chi_{h'}\rangle$. Because
all nonzero amplitudes of each $\chi_h$ are equal and positive,
$V_{hh'}$ equals $G_{hh'}$ times the uniform average of
$e_{\min}(v)$ over the common output pairs of $\chi_h$ and
$\chi_{h'}$. Put $\nu=\min(|h-h'|,m-1)$. Since the common pairs have
probability $G_{hh'}=2^{-\nu}$ under the uniform distribution on the
support of $\chi_h$, conditioning on this intersection increases the
probability of any left event by at most $2^\nu$.

For a uniform $v\in\mathcal V_h$, the event $e_h-e_{\min}(v)\ge u$
lies in the union of those $\mathcal V_a$ with $e_a\le e_h-u$, so
counting dimensions yields
\begin{equation}
 \Pr_{\mathcal V_h}(e_h-e_{\min}\ge u)
 \le\sum_{a:e_a\le e_h-u}
             \frac{|\mathcal V_h\cap\mathcal V_a|}{2^{e_h}}
 \le M2^{-u}.
\end{equation}
On the common output pairs the same event therefore has probability at
most $\min(1,M2^{\nu-u})$. Summing over $u\ge1$ by splitting at
$u_0=\lfloor\log_2M+\nu\rfloor$ bounds the nonnegative expected deficit
$e_h-\E_{\rm common}[e_{\min}]$ by
$\sum_{u=1}^\infty\min(1,M2^{\nu-u})\le u_0+2\le\log_2M+\nu+2$. Applying
the same one-sided bound with $h'$ as the initial count and averaging
the two inequalities gives
\begin{equation}\label{eq:L-error}
 \left|V_{hh'}-\tfrac12(e_h+e_{h'})G_{hh'}\right|
 \le G_{hh'}(\log_2M+\nu+2).
\end{equation}
Because $G_{hh'}$ decays geometrically in $|h-h'|$ apart from the
bounded corner correction, the right-hand side has row sums
$O(\log M)$, and the Schur test yields
\begin{equation}
 \left\|V-\tfrac12(EG+GE)\right\|\le C\log M.
\end{equation}
Using $Z\ge\|c\|^2/12$ once more, we obtain
\begin{equation}
 \sum_vP(v)e_{\min}(v)=\frac{c^\dagger Vc}{Z}
 \ge\frac{c^\dagger(EG+GE)c}{2Z}-C'\log M.
\end{equation}
Combining this lower bound with \eqref{eq:diagonal-energy} and
\eqref{eq:coherence-cost} proves Lemma~\ref{lem:coherent}. Notice that
every step holds uniformly for arbitrary complex vectors $c$,
including the interfering amplitudes of the XXZ evolution.
\end{proof}

\end{document}